\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Recovering minimal method bases}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Recovering Minimal Method Bases from Clause Structure},
  pdfkeywords={proof complexity, polynomial calculus, treewidth, method bases, clause exchange}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\bits}{\{0,1\}}
\newcommand{\PCR}{\mathsf{PCR}}
\newcommand{\ddic}{\mathfrak d}
\newcommand{\red}{\operatorname{red}}
\newcommand{\tor}{\operatorname{tor}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\flatcost}{\mathsf{Flat}}
\newcommand{\hybcost}{\mathsf{Tree}}
\newcommand{\BB}{\mathcal B}
\newcommand{\smin}{\min_{\subseteq}}
\newcommand{\spn}{\operatorname{span}}
\begin{document}
\title{Recovering Minimal Method Bases\\[2pt] from Clause Structure}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
Which sets of fields admit short proofs when provers can exchange
certified clauses? We study polynomial calculus with twin variables
on unsatisfiable Boolean formulas. Suppose that fixing a boundary
of variables leaves each contradictory component encoded as a
bounded-degree modular flow problem, and that the graph on the
boundary obtained by completing component neighborhoods to cliques
has logarithmic treewidth. For each assignment satisfying the
boundary clauses, take the smallest treewidth of a contradictory
flow graph, counting a match with an available characteristic as
zero. Let $W$ be the largest of these minima, or zero if there
are no such assignments. For input size $N$ and minimum proof size
$s$ we prove $\log(2+N+s)=\Theta(\log(2+N)+W)$, even with branching
and unrestricted clause exchange. For recognizable encodings
and a suitable list of candidate bags computable in polynomial
time, we construct proofs in time polynomial in $N+s$ without
being given the boundary. At a known scale with uniform separation we
recover all inclusion-minimal feasible field sets from each
sufficiently large member of a family. We give distinct obstructions
to recovering a finite threshold without its boundary and to
inferring family-wide feasibility from one input.
\end{abstract}
\noindent\textbf{Keywords.} Proof complexity, polynomial calculus,
treewidth, method bases, clause exchange.
\section{Which fields suffice?}\label{sec:intro}

Suppose a Boolean selector chooses between two pairs of inconsistent
systems of flow equations. On one branch the moduli are $2$ and $3$,
and on the other they are $2$ and $5$. On each branch a contradiction
from either system suffices. If their treewidth grows
faster than the logarithm of the input size,
a natural prediction is that the minimal choices of characteristics
are
\[
                       \{2\}\qquad\text{and}\qquad\{3,5\}.
\]
The first choice works on both branches. The second uses different
fields on different branches. But why should a proof that passes
arbitrarily many certified clauses between fields have to respect
this description? And what if the selector is not marked in the
input?

We address these questions for a fixed finite choice of fields.
A \emph{method basis} of a family is an inclusion-minimal nonempty
set of fields permitting polynomial-size proofs throughout the
family. The distinction between inclusion and cardinality already
matters in the example. The two-field set is minimal because
neither field works on both branches. Example~\ref{ex:selector}
makes this prediction precise. This is an inverse problem for the notion
of a method basis in \cite{LiD,LiM}. The input consists of clauses,
and the question is which combinations of methods suffice.
We distinguish three conclusions.
\begin{enumerate}
\item A structural estimate holds for \emph{every} qualifying
boundary, whether or not it is known. Its two extrema correspond
to fixing the boundary adversarially and then choosing one
contradictory component. The estimate accounts for unrestricted
communication, including transfers between fields whose
characteristics all differ from the modulus of a local contradiction.
\item If candidate bags can be listed efficiently, a search on
connected sets and assignments to their neighborhoods constructs
short proofs. It can change its choice of the next bag with
the assignment. It need not reconstruct a common boundary. Even for a fixed
formula, two valid boundaries may produce different answers
at the same finite threshold (Proposition~\ref{prop:two}).
\item A finite threshold yields a hitting problem. Passing from
that problem to all bases of an infinite family requires further
information. We give a sufficient separation condition and prove
an obstruction to universal recovery from individual inputs.
\end{enumerate}

\subsection{Relation to earlier work}

\hl{Proof systems}
Polynomial calculus with resolution ($\PCR$) uses
a variable for each literal \cite{ABRW}. Characteristic-sensitive
degree lower bounds for modular contradictions and the use
of relations between monomials appear in \cite{BIK}. For ordinary polynomial calculus, Hakoniemi
\cite[Theorems~3 and~5]{Hak} projects monomial supports onto
one of two disjoint blocks, also after fixing shared variables.
We use the sparse dictionary criterion and independent minimum
law of \cite[Theorems~4.1 and~5.2]{LiD}. The operations here
include multiplication by dictionary words with cancellation
and repeated publication across fields. We give the versions needed
here with proofs, including a direct count for branching. Work on
synchronized proofs \cite{LiC} studies composition of local
derivations. Our question concerns a cost determined by a graph
on each restricted input, with no local proof budgets given.
The realization theorem of \cite{LiM} constructs families with
prescribed feasible sets. Here the clauses are given and those
sets are unknown.

\hl{Graph lower bounds and algorithms}
We use the reduction to a highly connected graph from de Colnet
and Mengel \cite{dCM}. The random spanning tree and the subsequent
restriction argument are based on Itsykson and Smirnov
\cite[Theorem~3.3 and Proposition~4.1]{IS}, who prove
automatability of resolution on Tseitin formulas.
The issue here is to control a sparse set of monomials in several
fields simultaneously. We use a local character calculation that
tests the vanishing of an individual word in all the fields by the
same condition on flows. This test is applied after every transfer.
Earlier structural proof search includes the construction of regular
resolution proofs from branchwidth \cite{AR}. We apply the treewidth algorithms of \cite{K,KL} to the
reconstructed graphs and, when a boundary is supplied, to
its torso.

\hl{Boundary methods}
Our boundary graph is the torso used in backdoor treewidth
for constraint satisfaction and SAT \cite{GRS,GRSSAT}. In the SAT
incidence graph, a path between two boundary bits with no internal
boundary bit gives exactly an edge of our torso. The boundary need
not be a strong backdoor to a fixed tractable language. Adaptive branching with
component recursion is also central to backdoor depth \cite{MSV}.
Exploiting a decomposition through available sets
without finding the decomposition occurs in the theory of tree
projections and local consistency \cite{GS}. For prior algorithms
testing whether available bags support a decomposition, see
\cite[Theorem~4.5 and Appendix~A]{GLPR}. Here only \emph{one}
local contradiction is required per surviving assignment. The
remaining satisfiable restrictions may be arbitrary. The search
returns certified algebraic proofs and we compare its cost with
unrestricted optimal proofs. Its candidate-bag hypothesis is
substantive.

\hl{Organization}
Section~\ref{sec:model} states the structural formula.
Sections~\ref{sec:dict} and~\ref{sec:flows} give its algebraic
and graph ingredients. Section~\ref{sec:cost} proves the formula.
The search and recovery results are in
Sections~\ref{sec:search} and~\ref{sec:bases}, respectively.

\section{Model and structural formula}\label{sec:model}

\subsection{Clauses, proofs and bases}
Let $F$ be a Boolean CNF on $n$ variables, called bits. We treat
clauses as sets, discard tautologies and duplicates, and put
$N=n+\sum_{C\in F}(1+|C|)$. The input explicitly lists the $n$ bits, including any unused bits.
Write $L_N=\log(2+N)$, with natural logarithms. A restriction
deletes satisfied clauses and false literals. An empty conjunction
is true and the empty clause is false.

Fix a finite nonempty set $\Pi$ of primes and one fixed finite
field $K_\ell$ of each characteristic $\ell\in\Pi$.
A method set is $\varnothing\ne S\subseteq\Pi$. In each of these
fields use formal polynomial variables $x_i,\bar x_i$ for a bit and
its complement. An equation is written with right side zero.
The Boolean axioms are $z^2-z$ for each symbol and
$x_i+\bar x_i-1$ for each bit. For a literal $l$ write $z(l)$
for its symbol. The equation of a clause $C$ is its falsity mask
\[
              P_C=\prod_{l\in C} z(\neg l),\qquad P_\emptyset=1 .
\]
A $\PCR$ derivation uses the axioms, premise equations, linear
combinations of two earlier lines and multiplication by one symbol.
A refutation ends in $1$.

\begin{definition}[Certified exchange]\label{def:proof}
A flat proof is a sequence of clauses ending with the empty clause.
Each clause $C$ is certified in one field with characteristic in $S$
by a refutation from $F$, earlier clauses, and temporary units
falsifying $C$. Only $C$ is added to the common premises.
A branching proof is a finite binary tree. At a node one may
certify a list of clauses with the path units also available.
An internal node queries one of the input bits. Both children
inherit all lists on the path and add opposite unit assignments
for that bit. A clause certified at a node is available to all
later certificates there and at its descendants. Each leaf closes by
certifying the empty clause. No information travels between siblings.
\end{definition}

Any field in the method set can certify or use a clause of
arbitrary width.
No fresh bits are available. Charge one per certificate and target
literal, one per written line and expanded monomial occurrence,
and one per tree node, including leaves in the branching model.
All used premises are written as lines. Reusing an earlier line
within one certificate requires only its index. All coefficients
have constant cost. The minimum sizes are $\flatcost_S(F)$ and
$\hybcost_S(F)$, respectively. Under this convention exponents in
a proof of size $s$ are at most $N+s+2$ by the multiplication rule.
Thus charging the full explicit strings instead changes the bounds
below by at most polynomial factors with the input term included.

For a sequence $\mathcal F=(F_j)$ of contradictions with
$N_j\to\infty$, $S$ is \emph{feasible} if
$\flatcost_S(F_j)\le (2+N_j)^d$ for a constant $d$ independent
of $j$. Write $\mathcal U(\mathcal F)$ for these sets and
$\smin\mathcal U(\mathcal F)$ for the method bases. The collection
of feasible sets is upward closed and can be empty. Feasibility
is a uniform assertion over a sequence. We will use a separate
finite threshold when discussing a single input.

\subsection{The rows seen from a boundary}

The primal graph $P$ has one vertex per bit and joins bits in a
common clause. For $Y\subseteq V(P)$ let $F_0$ consist of the
clauses entirely on $Y$. For each component $U$ of $P-Y$ let
$B_U=N_P(U)$ denote its external neighborhood. The \emph{torso}
$\tor_P(Y)$ is $P[Y]$ with every $B_U$ made a clique.
For $a\in\bits^{B_U}$ the row $H(U,a)$ consists of the clauses
meeting $U$, restricted by $a$. These are clauses on $U$ alone.
A clause meeting two distinct components would join them in $P$.
Hence, for every assignment $y$ on $Y$ satisfying $F_0$,
\begin{equation}\label{eq:decompose}
             F|_y=\bigwedge_{U} H(U,y|_{B_U})
\end{equation}
is a conjunction on disjoint sets of bits. We form the components
\emph{before} applying $y$. A row may subsequently lose clauses
and may even become an empty conjunction.

A tree decomposition has bags covering vertices and edges, with
the bags of each vertex forming a connected subtree. Its width is
the maximum bag size minus one, and $\tw$ is minimum width.
A clique is contained in a bag by the Helly property of subtrees.
For the empty graph use one empty bag. A logarithmic bound on
torso bag size controls the size of each interface $B_U$, even
when $|Y|$ is large.

\begin{definition}[Direct flow row]\label{def:flow}
Fix a finite list of primes for flow labels, possibly outside
$\Pi$, and a degree bound $\Delta$. Let $G$ be a connected
loopless graph with at least two vertices and maximum degree at
most $\Delta$. Parallel edges have separate names. Orient the
edges and use the signed incidence matrix $A$ over $\F_p$, with
entries $+1$ and $-1$ at the endpoints and zero elsewhere. For $b\in\F_p^{V(G)}$ impose
\[
                    At=b,\qquad t\in\F_p^{E(G)} .
\]
In the one-hot encoding, bits $x_{e,a}$ indicate $t_e=a$.
For each edge use one positive clause requiring some value and
all pairwise negative exclusions. For every vertex include the
negative clause forbidding each incident tuple violating its
equation. For $p=2$ we also allow the one-bit encoding, with one variable
for each edge and one clause per violating tuple, falsified exactly
by that tuple on its star. A direct flow
contradiction $H_p(G,b)$ has $\sum_v b_v\ne0$.
\end{definition}
The sum condition is exact. With total zero, assign off-tree edges
arbitrarily and solve a spanning tree from its leaves. For nonzero
total the same procedure satisfies all but any designated vertex.

We impose the following \emph{row condition} on $Y$. Each $H(U,a)$
is satisfiable or is a direct flow contradiction after ignoring
unused bits. Use the same presentation for every $S$.
Proposition~\ref{prop:recognition} shows that any ambiguity
in the presentation leaves the score below unchanged.
Every clause retained in a row still meets its component. In
particular the empty clause, if present in $F$, is handled by
$F_0$. Define
\[
 q_S(H)=
 \begin{cases}
 \infty &\text{if $H$ is satisfiable},\\
 0 &\text{if $H=H_p(G,b)$ and $p\in S$},\\
 \tw(G)&\text{if $H=H_p(G,b)$ and $p\notin S$}.
 \end{cases}
\]
The structural quantity is
\begin{equation}\label{eq:width}
       W_S(Y)=\max_{y\models F_0}\ \min_{U}
                          q_S\bigl(H(U,y|_{B_U})\bigr).
\end{equation}
Here $\max\varnothing=0$ and $\min\varnothing=\infty$.
For contradictory $F$ the quantity is finite by
\eqref{eq:decompose}.

\begin{theorem}[Structural cost]\label{thm:cost}
Suppose $F$ is contradictory, $Y$ satisfies the row condition
and the torso admits a tree decomposition with each bag of
size at most $cL_N$ for fixed $c$.
For $D_S$ equal to $\flatcost_S$, $\hybcost_S$ or the minimum
detecting dictionary size $\ddic_S$ of Section~\ref{sec:dict},
\begin{equation}\label{eq:main}
             \log(2+N+D_S(F))=\Theta\bigl(L_N+W_S(Y)\bigr).
\end{equation}
The constants depend only on $c$, the fixed fields, the flow
primes and $\Delta$. Consequently, on a family with such boundaries $Y_j$,
\[
 \mathcal U(\mathcal F)=
  \{\,\varnothing\ne S\subseteq\Pi:
                  W_S(Y_j)=O(L_{N_j})\,\}.
\]
\end{theorem}

Thus the invariant up to constant factors is $L_N+W_S(Y)$.
Two qualifying boundaries always give the same answer about
polynomial feasibility, even when their unscaled scores differ. The input term in \eqref{eq:main}
matters when a large formula has a very small contradictory part.
No algorithm for finding $Y$ or deciding satisfiability of a
general row is assumed in this theorem.

\section{Sparse proofs and disjoint components}\label{sec:dict}

\subsection{The dictionary calculation}

We recall the unrestricted version of the sparse test from
\cite{LiD}. Represent a partial assignment $a$ by the \emph{word}
$e_a$ containing the symbol for each of its chosen values.
In the algebra over $K$ with relations
\[
        x_i^2=x_i,\qquad \bar x_i^2=\bar x_i,\qquad
                          x_i\bar x_i=0
\]
these words form a basis. For one bit this follows by evaluation
at $(0,0),(1,0),(0,1)$, and the general case follows by tensoring.
Write $\red$ for reduction. Conflicting assignments multiply to
zero and compatible ones to their union. In particular
we impose $x_i+\bar x_i-1$ separately as a premise.

A dictionary $D$ is any set of words containing $1$.
It need not contain all divisors of a word. For each
field independently put $V_K=\spn_K D$. Start with the retained
input masks $P_C\in D$ for $C\in F$, the equations $x_i+\bar x_i-1$ with both symbols in
$D$, and the words previously published. Compute the least subspace
$U_K\subseteq V_K$ containing these generators and closed under
\begin{equation}\label{eq:rule}
 f\in U_K,\quad h\in D\cup\{x_i,\bar x_i:1\le i\le n\},\quad
 hf\in V_K\quad\Longrightarrow\quad hf\in U_K .
\end{equation}
Publish each word of $D$ lying in any $U_K$ to all fields and
repeat to stability. Publication of $e_a$ means $e_a=0$ and
excludes $a$. For instance $x_i\bar x_j$ publishes the clause
$\neg x_i\vee x_j$. No general linear combination is transferred. Detection means that $1$ is obtained.
Write $\ddic_S(F)$ for the minimum cardinality of a detecting
dictionary, or $\infty$ if none exists. A satisfying assignment
prevents detection by evaluation. Conversely, on a contradiction
the full dictionary works. Each full assignment extends a false
clause mask, and successive uses of
\begin{equation}\label{eq:sum}
                      ux_i+u\bar x_i-u=0
\end{equation}
eliminate the bits. The same calculation within a bag will be
used repeatedly.

\begin{lemma}[Proof conversion, cf.~\cite{LiD}]\label{lem:conversion}
Detection is monotone under adding words and can be tested in
time polynomial in $N+|D|$. From a successful test one can produce
a flat proof in that time. In the reverse direction,
\[
        \ddic_S(F)\le 1+2\flatcost_S(F),
       \qquad \ddic_S(F)\le 2\hybcost_S(F).
\]
\end{lemma}
\begin{proof}
For each $h$ multiply a current basis by $h$ and form the matrix
of products, keeping coordinates outside $D$ too. Take the kernel
of the outside rows and add its images on the inside rows.
This implements \eqref{eq:rule} after all cancellations. Membership
is a linear test and every strict increase in dimension or in the
publication list consumes one of at most $|D|$ places per space
or list. All earlier steps remain legal upon enlargement.

To recover formal lines, store how every basis vector was added.
For a product, form the required linear combination and multiply
successively by the symbols of $h$. Reduce term by term using
idempotence and the identity
\[
             x_i\bar x_i=x_i(x_i+\bar x_i-1)-(x_i^2-x_i).
\]
Multiply the axioms by the remaining factors as necessary.
A product before normalization has at most $|D|$ monomials of
degree at most $2n+1$. Each reduction removes a repeated factor
or kills a monomial, using polynomially many written symbols. A word $g=z_1\cdots z_r$ obtained this way
is certified as a clause by adding the units for $g=1$. They give
$z_i-1=0$ by complementation. Subtract
$g-1=\sum_i(\prod_{j<i}z_j)(z_i-1)$ from $g$. Replaying the recorded
basis once per first publication, using only preceding batches,
takes polynomial time. There are at most $|D|$ replays, including
the terminal derivation where $g=1$ and no units are needed.

Conversely, at a certificate of $C$ under path $\rho$ put
$g=\red(e_\rho P_C)$. Prune the inconsistent child of any repeated
query, retaining preceding publications. If $g=0$, the clause
is already true on that path. Otherwise retain the nonzero
reductions of $u$ and $gu$ for every written monomial $u$ in
this certificate. The final line retains $g$. Simulate the
certificate multiplied throughout by $g$. Temporary and path
units vanish. Input and complement premises can be multiplied by
$g$. A previously certified clause $B$ from a prefix $\tau$ gives
the guarded premise $\red(e_\tau P_B)$. A nonzero premise was
published and its product by $g$ is $gP_B$ because $ge_\tau=g$.
If the premise was zero, then $gP_B=0$ already. Both inference rules
now follow by linearity and \eqref{eq:rule}. Hence $g$ can be
published.

Keep $1$ also. In the flat case the path is empty and the last
publication is $1$. For a tree, keep each path word and both
symbols of every remaining query. The two child exclusions imply
the parent exclusion by \eqref{eq:sum}. A full pruned tree with
$I$ queries and $V=2I+1$ nodes and with $T$ original monomial
occurrences needs at most $1+2T+V+2I=2(T+V)$ words, counting
$1$ twice if necessary. Pruned unary steps can be contracted by
concatenating their lists.
\end{proof}

\begin{remark*}
The use of characteristics as labels has an algebraic justification.
Within one characteristic, extending the prime field leaves the
detected words unchanged. The initial vectors and the matrices
of word multiplication have entries in the prime field. The
basis and kernel calculations above commute with extension of
scalars by row reduction. Membership of each individual word is
therefore unchanged, and induction gives the same publications
at every stage.
\end{remark*}

\subsection{The cost of an independent conjunction}

\begin{lemma}[Restriction and independent minimum, cf.~\cite{LiD}]
\label{lem:min}
Restriction cannot increase $\ddic_S$. For formulas $H_i$ on
pairwise disjoint bits,
\[
             \ddic_S\Bigl(\bigwedge_i H_i\Bigr)
                            =\min_i\ddic_S(H_i).
\]
\end{lemma}
\begin{proof}
Substitute the restriction in every retained word, discarding
zero images. The map respects products, takes a retained premise
to zero or a retained premise, and commutes with publication.
The easy direction of the equality embeds a local dictionary.

For the converse let $D_i$ be obtained from a global dictionary
$D$ by deleting all factors outside block $i$. Suppose no $D_i$
detects. In a fixed field let $V_i$ be its span and $U_i$ its
stabilized space, with quotient map $q_i:V_i\to V_i/U_i$.
Map each global word $m=\prod_i m_i$ of $D$ to
$\bigotimes_i q_i(m_i)$, extending linearly. All initial generators lie in the kernel, and $1$ has nonzero
image because every $q_i(1)$ is nonzero.

To check products, factor a legal multiplier as $h=\prod_i h_i$.
Each $h_i$ is legal locally, with $1$ allowed. The inclusion
$h_iU_i\cap V_i\subseteq U_i$ permits an extension
\[
 \widetilde q_i:V_i+h_iV_i\longrightarrow V_i/U_i,\qquad
                  \widetilde q_i(h_iU_i)=0 .
\]
Indeed first extend by zero on $h_iU_i$, then extend on a
complement. Consequently $\widetilde q_i(h_iv)$ is a linear
function of $q_i(v)$. Tensor these linear functions. On a product
returning to $\spn D$ they give precisely the original map on
that product, including when terms outside $D$ have canceled.
Thus the kernel is closed under \eqref{eq:rule}.

A single word in this kernel has a zero tensor factor. Its local
word therefore belongs to a stabilized $U_i$ and is public in
that block in every field. The global word lies in every kernel.
Induction through all exchanges prevents detection. This proves
the converse since $|D_i|\le |D|$. Unused bits may be treated
as a block with no clauses.
\end{proof}

\subsection{Two ways to assemble a dictionary}

\begin{lemma}[Conditioning]\label{lem:lift}
Let $U$ be connected with external neighborhood $B$ in $P$,
and fix $a$ on $B$. If the restricted clauses meeting $U$ have
a detecting dictionary $D_a$ on $U$, the words $e_aD_a$ suffice
to derive $e_a$ globally, provided we also keep $1$, both
symbols of all bits, and all original clause masks.
\end{lemma}
\begin{proof}
Multiply every local calculation by $e_a$. A retained restricted
input is recovered under that factor from an original mask.
Complement equations come from the global ones. For a dictionary
multiplier $h$ use $e_ah$, since $e_a^2=e_a$. A symbol multiplier
remains available. Publication of $u$ becomes publication of
$e_au$. The final local word gives $e_a$.
\end{proof}

\begin{lemma}[Elimination in bags]\label{lem:bag}
Suppose a family of partial assignments on a set of bits is
forbidden, each within some bag of a tree decomposition.
If every full assignment extends a forbidden one, their exclusions
imply $1$ using all words within individual bags and the
corresponding complement equations.
\end{lemma}
\begin{proof}
Assign each exclusion to a containing bag. Root the tree. In a
bag eliminate any full bag assignment extending a local exclusion
by multiplication. Also eliminate assignments whose restrictions
to a child intersection have been excluded by that child. For
an intersection assignment with no remaining extension, sum out
the other bag bits by \eqref{eq:sum} in reverse order. This gives
an exclusion on the intersection with the parent. The remaining
assignments extend throughout their subtrees because child
extensions agree wherever they overlap, by connectedness of each
bit's bags. At the root the parent intersection is empty.
When exclusions come from different fields, publish them first
and use any single field for elimination.
\end{proof}

Adjacent bags with one contained in the other may be contracted
to the larger bag. In a reduced rooted tree each nonroot bag
introduces a distinct vertex. Thus on $v$ vertices at most $v+1$
bags are needed, each of size $k$ or less contributing at most
$3^k$ words.

\section{A single flow contradiction}\label{sec:flows}

The required local estimate concerns dictionary size itself.
In particular it has to hold when no field matches the modulus
but all fields can communicate.

\begin{theorem}[Flow estimate]\label{thm:flow}
Let $H=H_p(G,b)$, $m=|V(G)|$, $t=\tw(G)$ and $d$ be the number
of bits per edge. For $M=\ddic_S(H)$ one has $m+1\le M$ and
\[
 M\ \le\
 \begin{cases}
  m\,3^{d\Delta},&p\in S,\\
  (m+1)3^{d\Delta(t+1)},&p\notin S.
 \end{cases}
\]
If $p\notin S$, then $t\le 4608p\log(2+M)$. This last
inequality needs no bound on the degree of $G$.
\end{theorem}

\hl{Elementary bounds}
For each vertex $v$ choose an edge assignment satisfying all
equations except the one at $v$. Its bit encoding satisfies all
exactly-one constraints. It must violate a clause whose mask is retained
in the dictionary, so that mask evaluates to one.
Otherwise evaluation would preclude detection. Only a forbidden
tuple at $v$ can serve. This mask evaluates to zero on the chosen
assignments for all other vertices. The $m$ witnesses therefore
require $m$ distinct nonconstant masks, in addition to $1$.
In matching characteristic retain all words on each star.
On its complete bit assignments the invalid indicators vanish by
multiplication of the appropriate clause masks. Expand the constant
and each bit into complete indicators by repeated use of
\eqref{eq:sum}. It follows, by checking the coefficient of each
valid indicator, that the space contains
\[
       \sum_{e\ni v} A_{ve}\sum_{a\in\F_p}a x_{e,a}-b_v .
\]
For one-bit parity replace the inner sum by the bit. Summing
over vertices leaves a nonzero constant. In any characteristic
take a reduced decomposition of $G$ and replace each vertex
by all incident edge bits. Each bit occurs on the union of two
intersecting subtrees. Every input clause fits and
Lemma~\ref{lem:bag} gives the other upper bound.

\subsection{The graph used for restriction}

For the lower bound fix a detecting dictionary $D$ of minimum
size $M$. Assume $p\notin S$ and $t\ge3$. There is a simple
$3$-vertex-connected topological minor $J$ of $G$ of treewidth
$t$ \cite[Lemma~12]{dCM}. To see this, ignore multiplicities.
At a cut vertex split into two sides sharing that vertex.
At a separating pair in a $2$-connected graph split the components
into two nonempty groups and complete the pair to an edge on each
side. Each completed side is a topological minor, since an omitted
side supplies a path if needed. Decompositions glue at the common
clique. Thus one strictly smaller side retains treewidth $t$.
Iteration stops at the required graph. Its maximum degree is at
most $\Delta$.

We describe the modular substitution explicitly. For a parity
precedent in resolution see \cite[Lemma~30]{GIRS}.
Choose a charge vector $b^*$ on the branch vertices of the
subdivision with the original total, extended by zero elsewhere.
First fix values on $G$ of divergence $b-b^*$. Add to them the
signed values of the $J$-edges along their respective paths.
Now every original bit is a constant or a one-edge Boolean test.
All equations off the branch vertices hold identically, and at
a branch vertex the equation is precisely the corresponding
equation on $J$. Exactly-one constraints always hold. Each word
therefore becomes an indicator of a product of edge conditions.
Combine conditions on each edge and remove constant factors
before counting its support.

For $W\subseteq V(J)$ with $|W|\ge2$ let $\beta(W)$ be the
minimum number of edges whose deletion leaves at most half of
$W$ in each component. Put $B=\max_W\beta(W)$ and fix a maximizing
$W$. Then
\begin{equation}\label{eq:bal}
                          t+1\le 4B .
\end{equation}
Indeed, recursively decompose an induced vertex set $R$ whose
inner boundary (vertices in $R$ adjacent to its exterior) has
size at most $2B$. Start at the whole graph. At size at most
$2B$ take one bag. Otherwise pad the boundary to $2B+1$ vertices
and use a balancing cut of at most $B$ edges for this padded set
in $J$. Recurse on the components in $R$ after the cut.
Each is smaller and inherits at most $B$ old and at most $B$ new
boundary vertices. Use the old boundary and both endpoints of every
edge between distinct children as the parent bag. This covers all
crossing edges, and the intersection of the bag with each child
is exactly its inner boundary. Since the child root contains
that boundary, the bags form a decomposition as claimed.

\subsection{A restriction for the entire dictionary}

The distribution in the next lemma will leave enough edges free
to keep the graph connected while killing large word supports.

\begin{lemma}[Itsykson and Smirnov {\cite[Proposition~4.1]{IS}}]\label{lem:tree}
There is a distribution on spanning trees $T$ of $J$ satisfying
$\Pr[R\subseteq T]\le(2/3)^{|R|}$ for every edge set $R$.
\end{lemma}
\begin{proof}[Proof following {\cite{IS}}]
The exchange step is related to dependent rounding for matroid
bases \cite{CVZ}. Every nontrivial cut of $J$ has at least three
edges. Double
each edge, pack three disjoint spanning trees by the
Tutte--Nash-Williams theorem \cite{Kaiser}, and project them
back. Each edge has multiplicity $a_e\le2$ among the three trees.

For two unequal trees choose $e$ in the first alone. On the
second tree's path joining its endpoints take an edge $f$
crossing the cut left by deleting $e$ in the first tree.
Toss a fair coin to change just one tree, replacing $e$ by $f$
in the first or $f$ by $e$ in the second. Either change preserves
trees. Until agreement, $\sum_e a_e^2$ has conditional drift two.
As the potential is bounded, stopping first at any fixed time
gives a uniform bound on the expected truncated stopping time.
Agreement thus occurs almost surely. For every $R$, the product
$\prod_{e\in R}a_e$ is a bounded supermartingale. Each factor
has zero drift and the product of the two changed factors has
drift $-1$. Its terminal expectation is therefore at most
$2^{|R|}$, while its terminal value is
$3^{|R|}\mathbf 1_{R\subseteq T}$ for the common tree $T$.
\end{proof}

We adapt the cut argument of \cite[Theorem~3.3]{IS}.
We will need the same majority property simultaneously for
unions of six supports. We will obtain it for the free vertex
stars as well, using only the detection hypothesis.
Assume for contradiction that
\begin{equation}\label{eq:small}
            \log(2+M)\le \frac{B}{1152p} .
\end{equation}
Draw $T$ as above, leave its edges
free, and independently fix each other edge with probability
$1/2$ to a uniformly chosen value in $\F_p$. Let $J'$ consist of
the free edges on the same vertices. Adjust the charges by the
fixed contributions to obtain a vector $c$ on $J'$ of unchanged
nonzero total $\sigma$.

A nonzero word with genuine support $R$ survives with probability
at most
\begin{align*}
 \mathbb E\prod_{e\in R}
       (1-\delta+\delta\,\mathbf 1_{e\in T})
   &\le (1-\delta+2\delta/3)^{|R|}
       =(1-1/(6p))^{|R|},\qquad \delta=1/(2p).
\end{align*}
Indeed each nontrivial edge condition excludes at least one value.
Expand the product and apply Lemma~\ref{lem:tree}. Thus the
probability that some word of support larger than $B/96$ survives
is at most $M\exp(-B/(576p))$.

The list for the second failure event is fixed \emph{before
sampling}. It consists of the supports of nonzero routed word
images of size at most $B/96$, where size refers to support
cardinality. It has at most $M$ entries. For a union $R$ of at most six of these, $|R|\le B/16$.
Suppose $J'-R$ has no component with strictly more than half of
$W$. Merge its components into at most three classes, still
containing at most half of $W$ each. This is possible by merging
the two lightest classes while at least four remain. Conditional
on $T$, each class is a union of components of $T-R$. There
are at most $3^{|R|+1}$ colorings of these components. In each
balanced coloring at least $B$ original edges cross between
classes, of which at least $B-|R|$ outside $R$ must have been
fixed. None of these is a tree edge. A union bound for both
types of failure is
\[
        M e^{-B/(576p)}
       +(1+M)^6\,3^{1+B/16}2^{-15B/16}<1.
\]
For instance \eqref{eq:small} makes the first term at most
$M/(2+M)^2$ and the second at most $3e^{-B/2}$,
using $\log(1+M)\le B/(1152p)$ and $p\ge2$.

Fix a successful sample. Intersect the listed sets with $E(J')$.
Call the resulting sets \emph{scopes}, and let $\mathcal I_j$
consist of all subsets of unions of at most $j$ scopes. Every
surviving word is a function on one scope. For
every $R\in\mathcal I_6$, $J'-R$ has a unique strict majority
component $C_R$ with respect to $W$. If $R\subseteq R'$,
then $C_{R'}\subseteq C_R$.

\hl{Why the list contains every free star}
Fix a vertex $v$ of $J'$. It is a branch vertex of the subdivision
in $G$. Since $J'$ is connected, there is a flow with the sole
defect at $v$ for the corrected charges $c$. Restore the fixed
edges, route back to $G$, and encode the result. Its only
violated vertex equation in $G$ is at $v$. As in the elementary
lower bound, some retained tuple mask at $v$ evaluates to one.

That mask survives. Consequently its routed support before
sampling had size at most $B/96$ and was listed. After restriction
its support is exactly the free star of $v$. Indeed, each incident
free path has just one edge at $v$ and the specified tuple tests
one value of that path variable, up to a fixed shift and sign.
Distinct paths supply independent coordinates of the ambient
edge assignment space. All remaining factors are constant one
because the mask survives. Thus every free star is a scope.
In particular every symbol multiplier is supported on a scope
even if the symbol itself was absent from the dictionary.

\subsection{A zero test shared by all fields}

Our construction builds on the root-of-unity monomial relations of
\cite[Theorem~15 and Lemmas~17--18]{BIK}. For a single-field width argument on
expanders see \cite[Lemma~8.3]{LiW}. Related descriptions of
consistent partial group assignments via components after
edge deletion occur in \cite[Lemmas~4.3--4.6]{BG}. Here we
normalize potentials using only the selected scopes. This
will give an evaluation test for every transferable word.

Write $A'$ for the incidence matrix of $J'$. Work first in an
extension of one proof field containing a primitive $p$th root
$\omega$ of unity. Such a root exists since the characteristic
differs from $p$. The characters
\[
       \chi_\alpha(t)=\omega^{\alpha\cdot t},
       \qquad \alpha,t\in\F_p^{E(J')}
\]
form a basis of the functions on the free edge values by
orthogonality. Let $R_j$ denote the span of characters with
$\supp\alpha\in\mathcal I_j$. A function depending on one
scope belongs to $R_1$. We define a linear map $Q$ on $R_2$ so
that products may be tested even before terms cancel.

For indices in $R_2$ take equivalence modulo
$\operatorname{im}\bigl((A')^{\mathsf T}\bigr)$, the image of the transposed
matrix. For an equivalent pair choose the potential
$u_{\alpha\beta}$ with
\[
   (A')^{\mathsf T}u_{\alpha\beta}=\alpha-\beta,\qquad
   u_{\alpha\beta}=0\quad\text{on }C_{\supp(\alpha-\beta)}.
\]
It exists and is unique. The potential is constant on each
component after deleting the support of the difference and $J'$
is connected. For three equivalent indices the union of their
supports lies in $\mathcal I_6$. All three potentials vanish on
the majority component for that union, whence
\begin{equation}\label{eq:cocycle}
          u_{\alpha\beta}+u_{\beta\gamma}=u_{\alpha\gamma}.
\end{equation}
For each class $D$ of allowed indices choose a representative
$\alpha_D$. In the vector space over the extension field with
basis $(v_D)_D$, define $Q$ by linear extension of
\[
       Q(\chi_\alpha)=\omega^{u_{\alpha\alpha_D}\cdot c}v_D
                      \quad(\alpha\in D).
\]
In particular $Q(1)\ne0$.

\begin{lemma}[Multiplication and local evaluation]\label{lem:Q}
If $f,g\in R_1$ and $Q(f)=0$, then $Q(fg)=0$.
For a function $f$ depending only on the edges of $R\in\mathcal I_1$ and any vertex
$r\in C_R$ one has
\begin{equation}\label{eq:zero}
 Q(f)=0\quad\Longleftrightarrow\quad
 f(t)=0\ \text{for every }t\text{ with }
                  A't=c-\sigma\mathbf e_r ,
\end{equation}
where $\mathbf e_r$ is the coordinate vector at $r$.
\end{lemma}
\begin{proof}
Within a class the ratio of the two nonzero coefficients of
$Q(\chi_\alpha)$ and $Q(\chi_\beta)$ is
$\omega^{u_{\alpha\beta}\cdot c}$ by \eqref{eq:cocycle}.
Multiplication by a character in $R_1$ translates the indices
of $f$ into those of $R_2$. Equivalent indices stay equivalent
with the same difference and the same normalized potential.
Thus every class cancellation persists. Expand $g$ by linearity.

For \eqref{eq:zero} expand $f$ using indices supported in $R$.
The displayed affine space is a nonempty translate of $\ker A'$,
since the adjusted total is zero. Two characters restrict to
proportional functions there precisely when their difference
of indices annihilates $\ker A'$, equivalently when it lies
in the image of the transpose. Their ratio on the translate
is $\omega^{u_{\alpha\beta}\cdot c}$ since
$u_{\alpha\beta}(r)=0$. Up to nonzero scalars, distinct classes give distinct
characters of $\ker A'$. They are independent by orthogonality
because $|\ker A'|$ is a power of $p$, invertible in the
coefficient field. The two zero tests therefore agree.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:flow}]
Evaluate every retained word on the routed and restricted edge
values. These substitutions respect the reduced algebra. At a
branch vertex $v$, deleting its free star isolates it, so the
majority component for that star cannot contain $v$ as $|W|\ge2$.
Apply \eqref{eq:zero} on the whole star with the defect elsewhere.
This kills every forbidden tuple at $v$. At nonbranch vertices the
equations hold identically. The exactly-one conditions and the
complement equations also hold under the substitution.

In each field, images of dictionary vectors belong to $R_1$.
By Lemma~\ref{lem:Q} the kernel condition persists under every
legal multiplication, even when intermediate character supports
require $R_2$. If a word is published, its image is a Boolean
indicator on a single scope. By \eqref{eq:zero} it vanishes on
a set of flows defined over $\F_p$ independently of the proof
field. It therefore passes the same zero test in every receiving
field. Only this assertion about individual words is needed
across fields. Induction would give $Q(1)=0$, a contradiction.
Hence \eqref{eq:small} fails. Using \eqref{eq:bal} gives the
claimed bound, which also holds trivially when $t<3$.
\end{proof}

\section{From local costs to the whole formula}\label{sec:cost}

The two extrema in \eqref{eq:width} arise even without a flow
assumption. Define
\[
 R_S(Y)=\max_{y\models F_0}\min_U
                     \ddic_S(H(U,y|_{B_U})).
\]
Use the same empty-set conventions as for $W_S(Y)$.

\begin{proposition}[Boundary bounds]\label{prop:boundary}
For contradictory $F$ and a torso decomposition of bag size at
most $k$,
\begin{equation}\label{eq:local}
 R_S(Y)\ \le\ \ddic_S(F)\ \le\
 1+2n+|F|+(|Y|+1)3^k+n2^k R_S(Y),
\end{equation}
where $|F|$ counts clauses. For the upper bound it suffices to
have a collection of local dictionaries of size at most $R_S(Y)$
covering the assignments satisfying $F_0$.
\end{proposition}
\begin{proof}
Restrict to any $y\models F_0$. Apply Lemma~\ref{lem:min} to
\eqref{eq:decompose} and then maximize. In the other direction
select all rows of cost at most $R_S(Y)$, or any indicated cover.
Each $B_U$ fits in a bag, so there are at most $n2^k$ rows.
By Lemma~\ref{lem:lift} a selected row excludes its neighborhood
assignment. These exclusions and the clauses of $F_0$ have all
their scopes in bags, and by the cover property no full assignment
survives them. Apply Lemma~\ref{lem:bag} on a reduced tree.
The first three terms on the right pay for the constant, the
individual symbols and the input masks. The construction also
works with no selected rows when $F_0$ is contradictory.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cost}]
A row of finite score $q$ has a dictionary of size at most
$(2+N)^{O(1)}2^{O(q)}$ by Theorem~\ref{thm:flow}. Taking all rows of score
at most $W_S(Y)$ covers every $y\models F_0$. Using their sizes
in the proof of Proposition~\ref{prop:boundary} gives the upper
bound since $k\le cL_N$.

If $W_S(Y)>0$, choose a maximizing assignment. Every contradictory
row there has unmatched characteristic and treewidth at least
$W_S(Y)$. By Theorem~\ref{thm:flow} and the lower bound in
\eqref{eq:local},
$W_S(Y)=O(\log(2+\ddic_S(F)))$. For zero score the input term
alone supplies the lower bound. Apply Lemma~\ref{lem:conversion}
and the one-node simulation of a flat proof. Taking uniform
bounds over the family proves the final assertion.
\end{proof}

\section{Proof search without a marked boundary}\label{sec:search}

\subsection{A search using incomplete local tests}
Let $\BB$ be a downward-closed family of candidate bags on the
bits, containing $\varnothing$. Call $Y$ \emph{admissible} if
$\tor_P(Y)$ has a decomposition with bags in $\BB$. Write
\[
                    Z=\sum_{Q\in\BB}2^{|Q|}.
\]
Downward closure implies $2^{|Q|}\le|\BB|$ for every $Q\in\BB$.
Thus polynomial enumeration of $\BB$ implies polynomial $Z$
and logarithmic bag size. For instance one may take all bags of
fixed size or smaller. In bounded-degree primal graphs one may
also take every subset of every connected set of size at most
$cL_N$. A traversal of a spanning tree of such a set uses at
most $2cL_N$ steps. Enumerating these walks and taking subsets
costs polynomial time for fixed degree bound and $c$. Listing
\emph{all} logarithmic-size subsets on unrestricted inputs need
not be polynomial.

More generally, a fixed polynomial-time procedure may output a
list $\mathcal Q(F)$ of sets of size at most $cL_N$. Take $\BB$ to
be their downward closure with $\varnothing$ added. Then
\[
 Z\le 1+\sum_{Q\in\mathcal Q(F)}3^{|Q|},
 \qquad \sum_{A\subseteq Q}2^{|A|}=3^{|Q|}.
\]
Only one qualifying decomposition needs to have each bag
contained in a listed set. For an algorithm on the CNF alone,
the list must be generated from the input.

Fix $S$. Use a deterministic local routine which either gives a detecting dictionary
on a row or declines. Verify every success. It may decline even
on contradictory rows. Define $B_U=N_P(U)$ and $H(U,a)$ as before
for any nonempty connected $U$ with $B_U\in\BB$. The state
$(U,a)$ asserts that $e_a$ can be excluded by using clauses
meeting $U$.

\begin{theorem}[Hidden boundary search]\label{thm:states}
Given $F$ and $\BB$, there is a search with at most $nZ$ states. It constructs a
detecting dictionary whenever some admissible $Y$ has the
following property. For each $y\models F_0$ the routine succeeds
on at least one component row in \eqref{eq:decompose}. A local
success means that the proposed dictionary passes the test of
Lemma~\ref{lem:conversion}.
If the search uses local witnesses of sizes $M_i$, counting
each selected state only once, its output has size at most
\begin{equation}\label{eq:statecost}
                       1+2n+|F|+Z+\sum_i M_i.
\end{equation}
The running time is polynomial in $N+Z$ and the total time
and output length of the local calls. No boundary is supplied.
\end{theorem}

\begin{proof}
Enumerate the components of $P-Q$ for $Q\in\BB$, merging
duplicates. Each has external neighborhood contained in $Q$.
Every required connected $U$ occurs by taking $Q=B_U$.
Listing the assignments on the actual neighborhood gives at
most $nZ$ states. Accept an input empty clause immediately.
Process states in increasing $|U|$ using the following rules.
\begin{enumerate}
\item Accept a verified local success for $H(U,a)$.
\item Otherwise scan bags $Q$ with
$B_U\subsetneq Q\subseteq B_U\cup U$. Put $D=Q\setminus B_U$.
For this split to succeed, every assignment $b$ on $Q$ extending
$a$ must satisfy at least one of the following conditions.
\begin{itemize}[leftmargin=1.6em]
\item A clause contained in $Q$ and meeting $D$ is false under $b$.
\item Some component $V$ of $P[U\setminus D]$ has an accepted
state $(V,b|_{B_V})$.
\end{itemize}
Accept if one split succeeds. All children are smaller and have
$B_V\subseteq Q$.
\end{enumerate}
The search succeeds if it accepts a connected component of $P$
at the empty assignment. Store one justification per accepted
state. Scanning bags and assignments gives the stated time bound.

\hl{Extraction}
Trace the justifications of one successful root. A local witness
gives $e_a$ by Lemma~\ref{lem:lift}. In a split each extension
word $e_b$ follows by multiplying a false clause mask or a child
exclusion by $e_b$. Keep the words for $a$ together with each
prefix of the answers on $D$ in a fixed order. Sum out the bits
of $D$ by \eqref{eq:sum}. This proves $e_a$ and at the root gives
$1$. The domains of all prefix words are candidate bags, so the
union of these words has size at most $Z$. Each local witness
can be used repeatedly after publishing its conclusion. This
proves \eqref{eq:statecost}.

\hl{Completeness}
Fix an admissible $Y$ and its decomposition for the argument.
Suppose the search fails. Consider an unaccepted state $(U,a)$
with $B_U\subseteq Y$ contained in one torso bag. We claim that
$a$ extends over $U\cap Y$ so that every boundary clause meeting
$U$ is true and no component of $P-Y$ inside $U$ gives a local
success. Here a boundary clause means a member of $F_0$.
Every component of $P-Y$ meeting $U$ lies entirely in it, since
all external neighbors are in $Y$.

Prove the claim by induction on $|U|$. If $U\cap Y$ is empty,
$U$ itself is a component of $P-Y$ and the local rule failed.
Otherwise $U\cap Y$ is connected in the torso. In a path in $U$
one can shortcut every excursion through private vertices by a
clique edge. The same argument shows that each vertex of $B_U$
has a torso neighbor in $U\cap Y$.

The bags meeting $U\cap Y$ therefore induce a connected subtree.
Starting at a bag containing $B_U$, take the nearest bag $Q'$
of this subtree. It contains $B_U$, since for each boundary
vertex a bag of that subtree contains it together with a neighbor
and the path to that bag passes through $Q'$. Put
$D=Q'\cap U$ and $Q=B_U\cup D$. Downward closure makes this
nonempty split available. Its failure provides an extension $b$
with no indicated violation and with all child states unaccepted.
Their neighborhoods lie in $Q\subseteq Q'\subseteq Y$, so the
same bag $Q'$ verifies the induction hypothesis for every child.
Each component of $P-Y$ inside $U$ lies within one child, since
$D\subseteq Y$. Apply induction and combine the assignments. No clause can meet distinct
children, so this satisfies the claim.

Finally apply the claim at each component of $P$ with empty
neighborhood. Together the extensions satisfy $F_0$ and avoid
every local success, contradicting the cover hypothesis.
\end{proof}

\begin{example}[An adaptive advantage]\label{ex:split}
Let $C(u,w)$ consist of all four clauses on the two bits $u,w$,
each clause containing one literal of each bit. Append $x$ to
every clause of $C(y,w)$ and $\neg x$ to every clause of $C(z,w)$.
Allow subsets of $\{x,y\}$ and $\{x,z\}$ as bags. Let the routine
succeed only on opposite units. Split on $x$ and then on $y$ at
$x=0$ or $z$ at $x=1$. Each extension gives opposite units on $w$.

A fixed admissible $Y$ cannot contain $w$, and including both
$y,z$ would make them adjacent through $w$ in the torso. For
$Y\subseteq\{x,y\}$ choose $x=1$ if present, and for
$Y\subseteq\{x,z\}$ choose $x=0$ if present. The remaining
bits of $Y$ may be set arbitrarily. No boundary clause is false
and no opposite units arise. Thus the very same routine gives
no fixed cover.
\end{example}

\subsection{Finding and refuting the flow rows}

A positive test must exhibit an actual contradictory presentation.
For scoring we recover the prime and a graph whose treewidth
can be tested separately. The
orientation, charges and alphabet orders need not be unique.

\begin{proposition}[Recognition]\label{prop:recognition}
For fixed flow primes and degree bound, direct flow contradictions
of Definition~\ref{def:flow} are recognizable in polynomial time
from their clauses alone. No alphabet orders, vertex labels or
edge orientations are needed. All successful presentations give
the same prime and treewidth.
\end{proposition}
\begin{proof}
Ignore unused bits. Try one-bit parity when allowed and each permitted one-hot
format. Reject any candidate violating a required check. At the
end of each trial verify graph connectivity, degree bounds, nonzero
charge sum and exact equality of the regenerated clause set with
the input. Thus even a row outside the promise can never cause a
false success.

\hl{Recovering stars}
For parity group clauses by unsigned support, reading their
falsifying assignments as forbidden tuples. For a one-hot
candidate the positive clauses must partition the bits into
alphabets of size $p$. Check and remove the within-alphabet
binary exclusions as well as the positive clauses. Each remaining
clause must be negative with at most one bit from each alphabet.
Group these clauses by their sets of alphabets. In particular a
width-two star is distinguishable from a within-alphabet exclusion.

With at least three vertices, distinct stars of a connected
loopless multigraph have distinct edge sets. Equal stars would
give a separate two-vertex component. Each group thus represents
a vertex. Require every edge to occur in exactly two different
groups and join them, keeping parallel edges distinct. With only
one group, the only possibility is two vertices with every edge
between them. In this case inconsistent charges forbid all tuples
on that support. Test this directly and use charges $0,1$ with
all edges oriented alike. In the one-bit case with several groups,
check each complete parity table and read its charge.

\hl{Recovering unordered alphabets}
For one-hot tables with several groups, write the allowed tuples
at $v$ in the form
\[
       \sum_{e\ni v}\phi_{ve}(s_e)=b_v,
\]
where each $\phi_{ve}$ is a bijection from the edge symbols to
$\F_p$ and the two maps of an edge are negatives of one another.
Choose a distinguished symbol $o_e$ on each edge and require
$\phi_{ve}(o_e)=0$. Subtracting its old image from each map and
adjusting the charges makes this normalization possible without
changing their total.

Guess the map at one end of one edge. There are $(p-1)!$ trials.
At a vertex with one known map, say for $e$, set all other
symbols to their distinguished values. The unique allowed
symbol on $e$ gives $b_v$ by its known image. For any other edge
$f$ and symbol $s$, change just the symbol on $f$ to $s$.
If the unique allowed symbol on $e$ is now $u$, then
$\phi_{vf}(s)=b_v-\phi_{ve}(u)$. Check uniqueness, bijectivity
and the entire table. Propagate negatives to opposite endpoints
and require consistency on revisits. Connectivity reaches all
vertices. A valid presentation survives the trial corresponding
to its normalized initial map. Choosing one endpoint per edge
as positive now gives ordinary edge labels. Reject oversize stars
before enumerating tables. All local computations have bounded
size for the fixed parameters.

\hl{Overlap of formats}
Within either format the graph has been determined. A one-bit
contradiction that also has a one-hot presentation can contain
no clause of mixed signs. A vertex of degree at least three
would have a mixed forbidden pattern. A two-vertex contradiction
on at least two edges would also have one, and a single edge
would require a positive unit. In the remaining path or cycle,
every degree-two star must contribute both the positive and the
negative binary clause, and a leaf may contribute only a negative
unit. The positive clauses must partition the bits, so every edge
has exactly one degree-two endpoint. This leaves the two-edge path,
also representable by a single one-hot edge. In either case the
prime is two and the treewidth is one.
\end{proof}
\begin{theorem}[Search and finite bounds]\label{thm:pass}
Assume $\BB$ is listable from $F$ in polynomial total time. Suppose a contradictory
$F$ has some admissible $Y$ satisfying the row condition.
For an integer $h\ge1$ there is a procedure on $F,h$ alone whose
set of successful method sets $\mathcal A_h(F)$ satisfies
\begin{equation}\label{eq:sandwich}
 \{S:W_S(Y)\le h\}\ \subseteq\ \mathcal A_h(F)\
         \subseteq\ \{S:W_S(Y)\le C(L_N+h)\}
\end{equation}
for a uniform constant $C$. It supplies dictionaries and flat
proofs for its successes in time $(2+N)^{O(1)}2^{O(h)}$.
For any single $S$, a proof can be found without a threshold
in time polynomial in $2+N+D_S(F)$ for any cost in
Theorem~\ref{thm:cost}.
\end{theorem}

\begin{proof}
Handle an input empty clause immediately. For each $S$ run
Theorem~\ref{thm:states} using Proposition~\ref{prop:recognition}
on its rows. Accept a recognized flow with matching characteristic
by the star construction. On each unmatched recognized presentation run
Korhonen's algorithm \cite{K} on the underlying graph. In
$2^{O(h)}m$ time it returns a decomposition of width at most
$2h+1$ or correctly reports that the treewidth exceeds $h$.
On receipt of a decomposition use the bit bags of
Theorem~\ref{thm:flow} and Lemma~\ref{lem:bag}. Otherwise skip
this presentation. Decline if no test works.

Each call, including on an unrelated state, has cost at most
$(2+N)^{O(1)}2^{O(h)}$. The same bound holds for the entire
search and conversion by Lemma~\ref{lem:conversion}. The number
of method sets is fixed. If $W_S(Y)\le h$, each required assignment
has a row accepted by this pass. Conversely a successful pass
writes an actual dictionary within its running time. Its size
and Theorem~\ref{thm:cost} imply the second inclusion even if
the search used splits unrelated to $Y$.

For a fixed $S$ try $h=1,2,\ldots$ until success. A search
that must halt off the promise can stop after $h=\max(1,N)$,
since all directly encoded graphs have treewidth at most $N$. By the first
inclusion the search stops by $\max(1,W_S(Y))$. The geometric
time bound and \eqref{eq:main} prove the assertion.
\end{proof}

This proof search uses no test for satisfiability on arbitrary
rows. A failed pass need not distinguish a satisfiable input
from an input lying outside the hypotheses. A successful pass
certifies a proof and need not identify any boundary.

\section{Recovering the minimal sets}\label{sec:bases}

\subsection{Finite thresholds when the boundary is supplied}

Fix $h\ge0$. Discard the assignments violating $F_0$, and also
those with a contradictory flow on a graph of treewidth at most $h$. For every surviving
assignment $y$, let $P(y)$ be the set of primes in $\Pi$ labeling
its contradictory flow rows. Then
\begin{equation}\label{eq:hitting}
    W_S(Y)\le h\quad\Longleftrightarrow\quad
           S\cap P(y)\ne\varnothing\quad
                           \text{for every surviving }y .
\end{equation}
Indeed the discarded assignments impose no condition, and a
survivor requires a matching characteristic in some row.
An empty $P(y)$ rules out all method sets. With no survivors
every nonempty set qualifies and the minimal sets are the
singletons.

\begin{theorem}[Finite selection at a specified boundary]\label{thm:finite}
Let $Y$ be given, with the row condition and a torso admitting
bags of size $O(L_N)$. For an integer $1\le h=O(L_N)$ one can
compute in polynomial time a collection $\mathcal T_h(Y)$ with
\begin{equation}\label{eq:finite}
 \{S:W_S(Y)\le h\}\ \subseteq\ \mathcal T_h(Y)\
       \subseteq\ \{S:W_S(Y)\le 2h+1\}.
\end{equation}
For each accepted set the algorithm constructs a detecting
dictionary. For each rejected set it returns a boundary assignment
witnessing $W_S(Y)>h$. In particular it finds all inclusion-minimal
nonempty sets at threshold $h$ if every \emph{score} $W_S(Y)$ is
at most $h$ or greater than $2h+1$. For $h=O(\sqrt{L_N})$ it
finds these sets exactly without a gap.
\end{theorem}
\begin{proof}
Build the torso. For a nonempty boundary run the algorithm of
\cite{K} with parameters $1,2,\ldots$ until it returns a
decomposition. It succeeds by the larger of one and the actual
treewidth, so the returned bags have logarithmic size and the
time is polynomial. For $Y=\varnothing$ use the empty bag.
List the component rows and run Proposition~\ref{prop:recognition}.
The row condition guarantees that every unrecognized row is
satisfiable.

For each $S$ mark the matching contradictions and the unmatched
ones on which the algorithm of \cite{K} at $h$ returns a
decomposition. For the set $M_S$ of marked rows we have
\[
     \{H:q_S(H)\le h\}\subseteq M_S
                       \subseteq\{H:q_S(H)\le 2h+1\}.
\]
Use the constructions of Theorem~\ref{thm:flow} on these rows.
Test whether some $y\models F_0$ avoids all marked neighborhood
assignments. All these constraints fit in torso bags. Run the
extension calculation of Lemma~\ref{lem:bag}, storing a surviving
extension for each surviving intersection assignment. Each bag
uses $2^{O(L_N)}$ entries with polynomial work per entry.

If the root has no extension, accept. The marked rows cover all
required assignments and the construction of Proposition~\ref{prop:boundary} yields a polynomial-size dictionary. Otherwise
recover a surviving $y$ by tracing the stored extensions from
the root. Every component row there has score greater than $h$.
This proves \eqref{eq:finite}. Under the score gap it is exact
even if some individual graphs have intermediate treewidth. At
the smaller scale replace the graph test on unmatched rows by
the exact algorithm of \cite{KL}, which takes $2^{O(h^2)}m^4$
time on $m$ vertices. In either exact case filter the constant
number of accepted sets by inclusion.
\end{proof}

The row condition is a promise. Without it, failure to recognize
a contradiction does not certify satisfiability. The negative
witness above is an assignment interpreted under the promise,
whereas the positive dictionary can be checked unconditionally.

\begin{proposition}[Two boundaries of the same formula]\label{prop:two}
Even under the gap in Theorem~\ref{thm:finite}, the exact
finite list can depend on $Y$. This holds for arbitrarily large
inputs with no unused bits and with $F_0$ empty for both choices.
\end{proposition}
\begin{proof}
Take $\Pi=\{2,3\}$, $h=3$, and any positive number of disjoint
copies of a one-bit parity contradiction on $K_9$. For the empty
boundary every component has treewidth $8>2h+1$, so the only
minimal set at threshold $h$ is $\{2\}$.

In the first copy split the nine vertices into parts of sizes
three and six. Let $Y$ be the eighteen bits for the edges internal
to the two parts. Each star still contains edges crossing the
partition, hence $F_0$ remains empty. At every boundary assignment
the restriction of that copy is the direct parity encoding on
$K_{3,6}$. Substituting internal edges shifts both endpoint charges
and preserves the odd total. The six bags consisting of the
three-vertex side and one vertex of the other side form a
decomposition of width three when joined in a path. Thus the
first copy now has score at most three for any method set, and
both singletons are minimal. A single bag $Y$ suffices for its
torso. Both boundaries are admissible even for the same candidate
family of all sets of at most eighteen bits.
\end{proof}

Here the actual asymptotic bases, as the number of copies grows,
are the two singletons for either boundary. The example isolates
the finite ambiguity from the family question.
\subsection{A single instance of a family}

The sets in Theorem~\ref{thm:finite} refer to a threshold on one
input. For the family question the threshold must have a uniform
meaning across lengths. The two obstructions below distinguish
failure of separation from lack of a common known scale.

\begin{theorem}[Eventual recovery]\label{thm:recover}
Let $\mathcal F=(F_j)$ satisfy the hypotheses of
Theorem~\ref{thm:pass} uniformly, with witnessing boundaries $Y_j$.
Suppose a polynomial-time computable integer scale $1\le h_N=O(L_N)$
is known. Suppose also that a fixed collection $\mathcal U$
of nonempty method sets satisfies
\begin{align}
 S\in\mathcal U &\ \Longrightarrow\
      W_S(Y_j)\le h_{N_j}\quad\text{for all sufficiently large }j,
        \label{eq:win}\\
 S\notin\mathcal U &\ \Longrightarrow\
      W_S(Y_j)/L_{N_j}\longrightarrow\infty .
        \label{eq:lose}
\end{align}
Then $\mathcal U=\mathcal U(\mathcal F)$. From the CNF input of
each sufficiently large member a polynomial-time algorithm recovers
all method bases and supplies a dictionary and a flat proof for
each of them. It takes neither $Y_j$ nor $\mathcal U$ as input.
\end{theorem}
\begin{proof}
The family assertion of Theorem~\ref{thm:cost} gives the equality,
since finitely many exceptions can be absorbed into a polynomial
bound. Run the single pass at $h_{N_j}$. By \eqref{eq:sandwich},
each member of $\mathcal U$ eventually succeeds and each
nonmember eventually fails. Take the largest of the finitely
many starting indices and filter the successes by inclusion.
\end{proof}

The same algorithm works for every family satisfying the
hypotheses with the specified procedures and scale. It does
not determine when the guarantee starts.
At a particular length, \eqref{eq:sandwich} also yields exact
selection if every score above $h$ exceeds $C(L_N+h)$. Near
the threshold it provides only the two inclusions.

\subsection{A selector and two limits of recovery}

For $r\ge4$ take $G_r=C_r\square C_r$, the toroidal grid with
$r$ rows and $r$ columns, and let $T_{p,r}$ be its direct flow
formula with one charge equal to one and all others zero.
Use any fixed bit order in each one-hot encoding.
Its length is $\Theta(r^2)$ for fixed $p$. The treewidth is at
least $r-1$. Indeed the crosses, each a row together with a
column, are pairwise intersecting connected subgraphs. The bags
meeting each cross form a subtree, so some bag meets them all.
Fewer than $r$ vertices miss a row and a column and hence a cross.
Each formula has connected primal graph since the clauses link
the incident edge alphabets at every vertex.

\begin{example}[The selector]\label{ex:selector}
Take $\Pi=\{2,3,5\}$ and four disjoint copies with labels
$2,3,2,5$ on $G_r$. Append $x$ to all clauses of the first
two copies and $\neg x$ to all clauses of the last two.
For $Y=\{x\}$ each inactive copy restricts to a true conjunction.
The active copies give the following computation, with
$t_r=\tw(G_r)$ and $0\le h<r-1$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$x$ & $P(y)$ & least score for $\{2\}$ &
 least score for $\{3\}$ & least score for $\{3,5\}$\\
\midrule
$0$ & $\{2,3\}$ & $0$ & $0$ & $0$\\
$1$ & $\{2,5\}$ & $0$ & $t_r$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Thus \eqref{eq:hitting} gives the minimal sets $\{2\}$ and
$\{3,5\}$. A missed pair costs $t_r$ and $t_r/L_N\to\infty$.
These are also exactly the method bases. Taking all singleton
bags and the empty bag suffices for hidden recovery at $h_N=1$.
\end{example}

\Needspace{9\baselineskip}
\begin{proposition}[Obstruction to unconditional recovery]\label{prop:no}
Even for the recognizable encodings with $Y=\varnothing$,
no rule on a single formula gives the method bases eventually
on every sequence of contradictions satisfying the row condition.
\end{proposition}
\begin{proof}
Use $\Pi=\{2,3\}$. On the pure sequence $(T_{2,r})$ the only
basis is $\{2\}$. On $(T_{3,r})$ it is $\{3\}$. A rule correct
eventually on both must give those respective answers for all
large $r$. Now choose $T_{2,r}$ at even $r$ and $T_{3,r}$ at
odd $r$. Each singleton fails on an infinite subsequence, so
the only basis is $\{2,3\}$. Each input is exactly an input of
one of the pure sequences. The rule is therefore wrong on every
sufficiently large member of the alternating sequence.
\end{proof}

The obstruction is informational and applies regardless of
running time. In this example each excluded singleton has
unbounded normalized score but also has score zero infinitely
often. This explains the role of divergence along the entire
sequence in \eqref{eq:lose}. The structural formula remains valid
on all three sequences.

There is a second quantifier issue. Even if each family admits
its own computable logarithmic scale, there need not be one
rule that succeeds on all families without knowing a suitable
scale.

\begin{proposition}[Dependence on the supplied scale]\label{prop:scale}
No single rule taking only the CNF as input is eventually correct
on every family that satisfies Theorem~\ref{thm:recover} for
\emph{some} polynomial-time computable logarithmic scale. This
holds with $Y=\varnothing$ and $\BB=\{\varnothing\}$ throughout.
\end{proposition}
\begin{proof}
Keep $\Pi=\{2,3\}$. For each fixed positive integer $k$, append
$2^{\lceil r/k\rceil}$ positive unit clauses on separate new bits
to $T_{2,r}$. They form satisfiable components. The treewidth of
$G_r$ is between $r-1$ and $3r-1$. For the upper bound use a path
of bags containing the first column and consecutive pairs of
columns from the second through the last. For fixed $k$, the
scale $h_N=3k\lceil\log_2(2+N)\rceil$ covers both singletons,
which thus form the list of bases.

Suppose one rule works eventually for every such $k$. For each
$k$ choose $r_k\ge\max(4,k^2)$ sufficiently large that the rule
reports both singletons and that input lengths strictly increase.
On this diagonal sequence
\[
 L_{N_k}=O(\log r_k+r_k/k)=O(r_k/k),\qquad
 \frac{W_{\{3\}}(\varnothing)}{L_{N_k}}
       \ \ge\ \frac{r_k-1}{L_{N_k}}\ \longrightarrow\ \infty .
\]
Every set containing $2$ has score zero. The diagonal sequence
therefore satisfies Theorem~\ref{thm:recover} with $h_N=1$
and has only the basis $\{2\}$. The rule fails on every member.
\end{proof}

A known scale is sufficient for the recovery guarantee. This
last proposition excludes a uniform rule with no scale information
over the whole indicated class. It does not assert that every
particular family requires external scale information.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\bibsep}{3pt}

\endgroup
\end{document}